\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\title{Dimensions of Varieties of Plane Keller Maps}
\author{Ryosuke Adachi}
\date{December 17, 2026}
\begin{document}
\begin{abstract}
Can one detect a counterexample to the plane Jacobian conjecture by comparing dimensions?
For each integer $d\ge 2$, consider the variety of polynomial maps of the complex plane
of degree at most $d$ with Jacobian determinant one.
We prove that this variety and its subset of automorphisms have the same dimension, $d+5$.
The maps in this variety that are not automorphisms form a set of dimension
at most $\lfloor 2d/3\rfloor+5$.
Thus every irreducible component of maximal dimension consists entirely of automorphisms,
and the comparison of dimensions detects no counterexample in the plane.
Together with a result of Furter on automorphisms, this gives reducibility of the
variety for every $d\ge 4$.
The proof combines a bound on tangent space dimensions with a count of the parameters
in a sequence of polynomial shears.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

A \emph{Keller map} is a polynomial self-map of complex affine space whose
Jacobian determinant is a nonzero constant.
The Jacobian conjecture asks whether every Keller map has a polynomial inverse.
In 2026, Alp\"oge exhibited a noninjective Keller map of $\mathbb C^3$, which
Freitas Ramos, Barros Hulak and de Queiroz verified formally \cite{AFP}.
Gao gives a self-contained account of the construction and counterexamples in
every dimension greater than two \cite{Gao}. The plane Jacobian conjecture remains open.
A counterexample would exist if, at some fixed degree bound, the space of
plane Keller maps had larger dimension than its automorphism locus.
Peretz proposed this comparison for maps fixing the origin
\cite[pp.~182--183]{Peretz}.

\subsection{Results}\label{subsec:results}
We allow arbitrary values at the origin and normalize the Jacobian determinant
to one by rescaling one output coordinate.
Let $J_d$ denote the affine variety of plane Keller maps $F=(P,Q)$ with
$\det DF=1$ and $\deg F=\max\{\deg P,\deg Q\}\le d$,
and let $G_d$ denote the subset of automorphisms.
Throughout, varieties are reduced but need not be irreducible.
For any subset $S$ of the coefficient space, we write $\dim S$ for the dimension
of its Zariski closure, with the convention $\dim\varnothing=-\infty$.

\begin{theorem}\label{thm:dimension}
For every integer $d\ge 2$,
\[
  \dim J_d=\dim G_d=d+5,\qquad
  \dim(J_d\setminus G_d)\le \lfloor 2d/3\rfloor+5.
\]
Every irreducible component of $J_d$ of dimension $d+5$ consists entirely of automorphisms.
\end{theorem}

\begin{corollary}\label{cor:reducible}
The variety $J_d$ is reducible for every integer $d\ge 4$.
\end{corollary}

\begin{proof}
Following Furter \cite[\S6]{Furter}, write $\mathrm{GA}_{2,d}$ for the variety
of polynomial automorphisms of $\mathbb C^2$ of degree at most $d$.
Rescaling the first coordinate gives an isomorphism
\[
 \mathrm{GA}_{2,d}\xrightarrow{\;\sim\;}\mathbb C^\times\times G_d,
 \qquad F=(P,Q)\longmapsto \bigl(c,(P/c,Q)\bigr),
 \qquad c=\det DF.
\]
If $J_d$ were irreducible, it would be its own component of dimension $d+5$,
so \cref{thm:dimension} would give $J_d=G_d$.
The product would then be irreducible, whereas Furter proved that
$\mathrm{GA}_{2,d}$ is reducible for $d\ge4$ \cite[Proposition~11]{Furter}.
\end{proof}

\subsection{Method of proof}\label{subsec:method}
We first normalize the value and derivative at the origin.
For a map $F=(P,Q)$ of degree $d$, choose one of the two components $P,Q$ that
has degree $d$. Each distinct linear factor of its degree-$d$ part defines a
point on the line at infinity, which we call a \emph{direction}. If that part is
proportional to a power of a linear form $X$, the single direction is the
direction of $X$.
In \cref{sec:leading} we show that there are at most two directions.

With two directions, we integrate the linearized determinant equation
and bound the dimension of the resulting space of polynomials in \cref{sec:tangent}.
With one direction, we lower the degree by a sequence of shears.
In \cref{sec:shears} we group consecutive shears in the same direction
and count their parameters. Induction on the degree gives both dimension bounds.

\subsection{Relation to earlier work}\label{subsec:earlier}
The new points in this paper are the equality $\dim J_d=\dim G_d$ for every $d\ge2$,
the bound on the dimension of $J_d\setminus G_d$, and the reducibility of $J_d$
for every $d\ge4$.

\emph{Closedness and irreducibility.} Bass, Connell and Wright proved that
$G_d$ is Zariski closed in $J_d$ \cite[I, Corollary (1.6)]{BCW}, and they
observed that if $J_d$ is irreducible and $\dim G_d=\dim J_d$, then $G_d=J_d$
\cite[I, Remark (1.7)]{BCW}. Furter showed that the irreducibility condition
fails for $4\le d\le 100$, using Moh's theorem that the plane Jacobian
conjecture holds in those degrees \cite[\S6, Corollary to Proposition~11]{Furter}.
\Cref{cor:reducible} extends the range to all $d\ge4$ without assuming the
conjecture in any degree.

\emph{The alternative on a component.} Jelonek and Xavier proved that every
irreducible component of $J_d$ either consists of automorphisms or has a
counterexample to the Jacobian conjecture as its general member
\cite[Theorem~2.2]{Jelonek}, \cite[Theorem~1.1]{Xavier}. Both proofs rest on the
closedness of the automorphism locus, which each of them proves again
\cite[Lemma~2.1]{Jelonek}, \cite[\S2]{Xavier}. \Cref{thm:dimension} decides the
alternative in the plane on every component of maximal dimension.

\emph{Questions of Peretz.} Peretz asks for the dimension and irreducibility of
$J_d(0)=\{F\in J_d:F(0)=0\}$ \cite[p.~180, questions after Remark~8]{Peretz}.
For $d$ a prime or a product of two primes, where the maps of degree exactly $d$
are known to be invertible, he states the equality of the two dimensions and the
reducibility of $J_d(0)$ for $d\ge4$ \cite[Theorem~4.1]{Peretz};
see \cref{rem:peretz}.
Since $J_d\cong\mathbb C^2\times J_d(0)$ by translation, \cref{thm:dimension}
gives $\dim J_d(0)=d+3$ for every $d\ge2$, and \cref{cor:reducible} makes
$J_d(0)$ reducible for every $d\ge4$.
\Cref{thm:dimension} rules out a strict dimension inequality in Peretz's comparison.

\emph{The dimension of the automorphism variety.} The product in the proof of
\cref{cor:reducible} recovers Furter's formula
$\dim\mathrm{GA}_{2,d}=1+\dim G_d=d+6$ for $d\ge2$ \cite[Proposition~10]{Furter}.
Removing the translations leaves $d+4$ for the automorphisms fixing the origin
with arbitrary nonzero determinant, the value Peretz reports
\cite[Theorem~5.1 and Corollary~5.1(1)]{Peretz}. His Definitions~2.4 and~2.5
also impose $\det DF=1$, which removes one more dimension and leaves $d+3$, the
value given above for $J_d(0)$.

\emph{The Jacobian conjecture.} \Cref{thm:dimension} supplies the dimension
hypothesis of \cite[I, Remark (1.7)]{BCW} for every $d\ge2$, so the irreducibility of
$J_d$ alone would give the conjecture in degree at most $d$; by
\cref{cor:reducible} that irreducibility fails for every $d\ge4$, and no degree
above three is decided this way. Since $G_d$ is closed, an irreducible component
of $J_d$ that is not contained in $G_d$ has a counterexample as its general
member. Its dimension is then at most $\lfloor 2d/3\rfloor+5$ by
\cref{thm:dimension}, smaller than $\dim J_d$ by at least $\lceil d/3\rceil$. The proof in \cref{sec:shears} also
restricts a counterexample of smallest degree: it has two directions, with
distinct multiplicities at least two, and therefore degree at least five. The
conjecture is known in the wider range $d\le100$ above, but this restriction
uses no input beyond \cref{sec:leading}. We do not decide the conjecture in
either direction, and whether $J_d\setminus G_d$ is empty remains open.

\subsection{Notation}\label{subsec:notation}
We use $x,y$ for the standard coordinates on the source plane and $X,Y$
for any two linearly independent linear forms in $x,y$.
In the coordinates $X,Y$, we write
\[
 [P,Q]=P_XQ_Y-P_YQ_X,
 \qquad P_X=\frac{\partial P}{\partial X},\quad
 P_Y=\frac{\partial P}{\partial Y}.
\]
A linear change of coordinates multiplies the bracket by a nonzero constant.
In the standard coordinates, $[P,Q]=\det DF$ for $F=(P,Q)$.

For a polynomial $P$, let $P_i$ denote its homogeneous part of total degree $i$. For a map $F=(P,Q)$ of degree $d$, we call each
nonzero member of $\{P_d,Q_d\}$ a \emph{leading form} of $F$.
At a point $F$ of a variety, $\dim_F$ denotes the local dimension, that is, the
largest dimension of an irreducible component through $F$.

\subsection{AI disclosure}
The results and proofs were obtained primarily with the help of GPT-6.3 Astra.
AI tools also assisted with the literature search, writing and review.
\section{Normalization and leading forms}\label{sec:leading}

\subsection{Removing the affine parameters}\label{subsec:affine}
Let $J_d^0$ consist of the maps $F\in J_d$ with $F(0)=0$ and $DF(0)=I_2$,
and set $G_d^0=G_d\cap J_d^0$. There is an isomorphism
\begin{equation}\label{eq:normalization}
 \mathbb C^2\times\mathrm{SL}_2(\mathbb C)\times J_d^0
 \longrightarrow J_d,\qquad (b,M,F)\longmapsto b+MF.
\end{equation}
Indeed, $\det D(b+MF)=\det M\det DF$, so the determinant stays equal to one
exactly when $\det M=1$. Given a map $f\in J_d$, take $b=f(0)$ and $M=Df(0)$,
which lies in $\mathrm{SL}_2(\mathbb C)$ because $\det Df=1$.
The remaining factor is $F=M^{-1}(f-b)$, which depends regularly on $f$
since $\det M=1$. The maps $f$ and $F$ have the same degree and are
invertible simultaneously. Restoring $b$ and $M$ adds five dimensions to each
normalized locus, carrying $J_d^0\setminus G_d^0$ onto $J_d\setminus G_d$.
Moreover, $G_d$ is closed in $J_d$ by \cite[I, Corollary (1.6)]{BCW}, so the
intersection $G_d^0=G_d\cap J_d^0$ is closed in $J_d^0$.

\subsection{Proportional leading forms}
A map of degree $d$ may have two components of degree $d$. The following lemma
makes the leading forms, and hence the directions, independent of the component
chosen. We use it in \cref{sec:shears}.

\begin{lemma}\label{lem:proportional}
Let $F=(P,Q)$ be a Keller map of degree $d\ge2$. If both $P_d$ and $Q_d$ are
nonzero, they are proportional. In particular the leading forms of $F$ have the
same linear factors with the same multiplicities.
\end{lemma}

\begin{proof}
The degree $2d-2$ part of the Jacobian determinant is $[P_d,Q_d]$, and it
vanishes because $2d-2>0$, so $dP_d\wedge dQ_d=0$. Contracting with the Euler
field $x\partial_x+y\partial_y$ gives $P_d\,dQ_d=Q_d\,dP_d$, since Euler's
identity contributes the same factor $d$ on both sides. Hence $P_d/Q_d$ has zero
differential and is constant.
\end{proof}

\subsection{A differential equation for weighted leading forms}\label{subsec:weights}
Assign weights $\rho,\sigma$ to the linear coordinates $X,Y$, respectively.
The \emph{weighted leading form} of $P$ is the sum of the terms of $P$
for which the weight $\rho i+\sigma j$ of $X^iY^j$ is maximal; that maximum is
the weight of the form.
By varying the weights we obtain partial degree bounds for two directions
and a degree-lowering substitution for one direction.

\begin{lemma}\label{lem:weighted}
Let $P,Q\in\mathbb C[X,Y]$ satisfy $[P,Q]=c_0\in\mathbb C^\times$.
Let $\rho,\sigma$ be coprime positive integers.
Using indeterminates $w,z$, define $R$ and $p\ne0$ by
\[
 P(w^\rho z,w^\sigma)=w^R p(z)+\text{terms of lower degree in }w.
\]
Then $R$ is the weight of the weighted leading form of $P$, and the coefficient
of $z^i$ in $p$ is the coefficient of $X^iY^{(R-\rho i)/\sigma}$ in that form.
Put $\nu=(\rho+\sigma)/R$. There exists a polynomial $U\in\mathbb C[z]$
satisfying
\begin{equation}\label{eq:weighted-ode}
 \frac{dU}{dz}-\frac{\nu U}{p}\frac{dp}{dz}=1.
\end{equation}
At every root $\alpha$ of $p$ of multiplicity $e$,
\begin{equation}\label{eq:root}
 U(\alpha)=0,\qquad (1-\nu e)\frac{dU}{dz}(\alpha)=1,
 \qquad\text{so }\nu e\ne1.
\end{equation}
In particular each distinct root of $p$ is a simple root of $U$, so $p$ has at
most $\deg U$ distinct roots. If $n=\deg U>1$, then
\begin{equation}\label{eq:count}
 n=\nu\deg p.
\end{equation}
\end{lemma}

\begin{proof}
The substitution sends $X^iY^j$ to $w^{\rho i+\sigma j}z^i$, and two monomials of
the same weight have different exponents $i$, so $p$ collects exactly the
coefficients of the weighted leading form, the coefficient of $z^i$ being zero
unless $(R-\rho i)/\sigma$ is a nonnegative integer.
Since $[P,Q]\ne0$, the polynomial $P$ is nonconstant and $R>0$.
Choose $p^{1/R}$ in an algebraic closure of $\mathbb C(z)$ and use it for
all fractional powers of $p$. Put $K=\mathbb C(z,p^{1/R})$.
In $K((w^{-1}))$, the series $T=P^{1/R}$ starts with $wp^{1/R}$,
so solving for $w$ gives $w=p^{-1/R}T+O(1)$ in $K((T^{-1}))=K((w^{-1}))$.

In the coordinates $T,z$ we have $P=T^R$. Since
$dX\wedge dY=-\sigma w^{\rho+\sigma-1}\,dw\wedge dz$,
the identity $dP\wedge dQ=c_0\,dX\wedge dY$ gives
\[
 \left(\frac{\partial Q}{\partial z}\right)_T
 =-\frac{c_0\sigma}{RT^{R-1}}w^{\rho+\sigma-1}
 \left(\frac{\partial w}{\partial T}\right)_z.
\]
Substituting the leading term of $w$ gives the leading term on the right,
\[
 -\frac{c_0\sigma}{R}p^{-\nu}T^{\rho+\sigma-R}.
\]
Expand $Q$ in $T^{-1}$ using the series for $w$ and let $q\in K$ be the
coefficient of this power of $T$ in $Q$. Taking the derivative coefficientwise,
$g=-Rq/(c_0\sigma)$ satisfies $dg/dz=p^{-\nu}$.

Now $p^\nu g$ solves \eqref{eq:weighted-ode}. The coefficients $\nu(dp/dz)/p$
and $1$ of that equation lie in $\mathbb C(z)$, and differentiation commutes with
conjugation because the derivation on $\mathbb C(z)$ extends uniquely to
algebraic extensions in characteristic zero. Hence every conjugate of $p^\nu g$
over $\mathbb C(z)$ solves \eqref{eq:weighted-ode}, and averaging the conjugates
gives a rational solution $U$.
If $U$ had a pole of order $\ell>0$ at a point $\alpha\in\mathbb C$, the coefficient of
$(z-\alpha)^{-\ell-1}$ on the left would be the leading Laurent coefficient
of $U$ times $-\ell-\nu\operatorname{ord}_\alpha p\ne0$.
This contradicts \eqref{eq:weighted-ode}, so $U$ is polynomial.

At a root $\alpha$ of $p$, the left side of \eqref{eq:weighted-ode}
would have a pole unless $U(\alpha)=0$. Comparing constant terms at
$\alpha$ now gives \eqref{eq:root}, whose second identity makes $\alpha$ a
simple root of $U$.
If $n=\deg U>1$, multiply \eqref{eq:weighted-ode} by $p$ and compare the
coefficients of $z^{\deg p+n-1}$. On the left this coefficient is the product of
the leading coefficients of $p$ and $U$ with $n-\nu\deg p$, while the right side
has degree $\deg p<\deg p+n-1$. This proves \eqref{eq:count}.
\end{proof}

\subsection{The case of two directions}
We now bound the number of directions and the partial degrees of a component.
These bounds will let us compute the degree after a shear in \cref{lem:shears}.
For the shape of leading forms see also
\cite[Theorem (18.13) and Corollary (18.15)]{Abhyankar}.

\begin{lemma}\label{lem:leading}
Suppose $[P,Q]\in\mathbb C^\times$ and $\deg P=m\ge2$.
Then $P_m$ has at most two distinct linear factors.
If there are two, choose them as coordinates and write $P_m=cX^AY^B$ with
$A+B=m$. Then $A\ne B$, both multiplicities are at least two, and
\[
 \deg_X P=A,\qquad \deg_Y P=B.
\]
In particular, $m/\gcd(A,B)\ge3$.
\end{lemma}

\begin{proof}
First apply \cref{lem:weighted} with $\rho=\sigma=1$ and choose coordinates with $P_m(1,0)\ne0$.
Then $p(z)=P_m(z,1)$ has degree $m$, and its roots account for all linear
factors of $P_m$. If there are at least two distinct roots, then $\deg U\ge2$
by \eqref{eq:root}, so \eqref{eq:count} gives $\deg U=(2/m)m=2$ and there are
exactly two. Equal multiplicities would give $e=m/2$, contrary to \eqref{eq:root}.

\smallskip
\noindent\emph{Partial degrees.}
Now take $P_m=cX^AY^B$ with $A,B>0$. Every other term $X^iY^j$ of $P$ has
$i+j<m=A+B$, hence $i-A<B-j$.
Suppose some term has $j>B$; such a term has $i<A$. As $\sigma/\rho$ increases
from one, the first ratio at which another term matches the weight of $X^AY^B$
is the minimum of $(A-i)/(j-B)$ over the terms with $j>B$.
Write this ratio in lowest terms as $\sigma/\rho>1$.

At these weights, \cref{lem:weighted} gives $R=\rho A+\sigma B$: a term with
$j\le B$ satisfies $\rho(i-A)<\sigma(B-j)$ and therefore has smaller weight,
while the minimality of the ratio gives $\rho(A-i)\ge\sigma(j-B)$ for the terms
with $j>B$. Every other term of weight
$R$ therefore has $i<A$, so $\deg p=A$. Since $\rho(i-A)=\sigma(B-j)$, all exponents
in $p$ are congruent modulo $\sigma$. Thus the nonzero roots occur in
orbits of size $\sigma$ under multiplication by $\sigma$th roots of unity,
with equal multiplicities in each orbit. There is at least one orbit
because $p$ has at least two terms. Each of the $\sigma$ roots in an orbit is a
root of $U$, so $\deg U\ge\sigma\ge2$ by \eqref{eq:root}, and \eqref{eq:count} gives
\[
 \sigma\le\deg U=\frac{(\rho+\sigma)A}{\rho A+\sigma B}<1+\frac{\sigma}{\rho}.
\]
For $\rho\ge2$ the right side is at most $\sigma$. Hence $\rho=1$ and
$\deg U=\sigma$. One orbit already accounts for all the roots of $U$,
so $p$ has no other roots, even at zero. Thus $p$ is a scalar multiple of
$(z^\sigma-\gamma)^\ell$ with $\gamma\ne0$ and $\ell\ge1$.
Now $\sigma=\deg U=\nu\deg p=\nu\sigma\ell$, contradicting \eqref{eq:root}.
This proves $\deg_Y P=B$. The argument used only $P_m=cX^AY^B$ with $A,B>0$,
so interchanging $X,Y$ gives $\deg_X P=A$.

\smallskip
\noindent\emph{Multiplicities.}
Write $c_0=[P,Q]$ in the current coordinates. If $B=1$, the partial degree
bounds give $P=a(X)Y+b(X)$, where $\deg a=A>0$ because the coefficient of
$X^AY$ in $P$ is $c\ne0$.
We can solve for $Y$ over $\mathbb C(X)$, so $Q\in\mathbb C(X)[P]$.
Differentiating at fixed $P$ gives
\[
 \left(\frac{\partial Q}{\partial X}\right)_P
 =Q_X-Q_Y\frac{P_X}{P_Y}=-\frac{c_0}{a(X)}.
\]
The right side is independent of $P$. Every coefficient of a positive
power of $P$ in $Q$ therefore has zero derivative and is constant.
It follows that $Q=\psi(P)+\eta(X)$ for $\psi\in\mathbb C[t]$ and
$\eta\in\mathbb C(X)$. But $\eta=Q-\psi(P)$ is a polynomial,
whereas $d\eta/dX=-c_0/a$ is not. This excludes $B=1$ and, by symmetry, $A=1$.
Dividing $A,B$ by their greatest common divisor gives distinct positive
integers, whose sum is at least three. Since $A+B=m$, this sum is
$m/\gcd(A,B)$.
\end{proof}

\subsection{Degree reduction in one direction}
Abhyankar's reduction lowers the degree of a polynomial with one point at
infinity \cite[Theorem (19.2) and Remark (19.3)]{Abhyankar}.
We need to track the degree of the other component under the same substitution.

\begin{lemma}\label{lem:reduction}
Suppose $[P,Q]\in\mathbb C^\times$, $\deg P=m\ge2$ and $P_m=cX^m$.
There exist an integer $s$ with $2\le s\le m$ and a scalar
$\lambda\in\mathbb C^\times$ such that $Y\mapsto Y+\lambda X^s$ lowers $\deg P$.
It also lowers $\deg Q$ unless $Q=\alpha X+\beta$ with $\alpha\in\mathbb C^\times$
and $\beta\in\mathbb C$, in which case it leaves $Q$ unchanged.
\end{lemma}

\begin{proof}
Some term of $P$ involves $Y$, since otherwise $P_XQ_Y$ could not be
a nonzero constant. As in \cref{lem:leading}, take the smallest ratio
$\sigma/\rho>1$ for which another term has the same weight as $X^m$.
In \cref{lem:weighted} we now have $R=\rho m$ and $\deg p=m$. The same congruence
of exponents gives at least one orbit of $\sigma\ge2$ nonzero roots, again
because $p$ has at least two terms. Each of them is a root of $U$, so
$\deg U\ge\sigma\ge2$ by \eqref{eq:root}, and \eqref{eq:count} gives
\[
 \deg U=\nu m=1+\sigma/\rho.
\]
Integrality and coprimality force $\rho=1$. Put $s=\sigma$.
Since $1+s<2s$, there is room for only one nonzero orbit.
Allowing also a root at zero, we obtain
\[
 p(z)=cz^j(z^s-\gamma)^\ell,\qquad
 A_0=cX^j(X^s-\gamma Y)^\ell,
\]
where $A_0$ is the weighted leading form of $P$,
$\gamma\ne0$, $\ell>0$ and $j+s\ell=m$. In particular $s\le m$.

The substitution $Y\mapsto Y+X^s/\gamma$, that is $\lambda=1/\gamma$, sends
$X^s-\gamma Y$ to $-\gamma Y$.
It therefore lowers the ordinary degree of $A_0$ from $m$ to $j+\ell$, which is
smaller than $m$ because $s\ge2$ and $\ell\ge1$. Since $\rho=1\le\sigma$, every
monomial has degree at most its weight, both before and after the substitution,
so the monomials of weight at most $m-1$ contribute degree at most $m-1$ and
$\deg P\le\max\{j+\ell,m-1\}=m-1$.

Let $B_0$ be the weighted leading form of $Q$ and $N$ its weight. Here $N\ge1$
because $Q$ cannot be constant.
If $m+N>1+s$, the part of weight $m+N-1-s$ of the constant bracket
$[P,Q]$ vanishes. Thus $[A_0,B_0]=0$. Contracting $dA_0\wedge dB_0=0$
with $X\partial_X+sY\partial_Y$ gives
\[
 mA_0\,dB_0=NB_0\,dA_0,\qquad B_0^m/A_0^N\in\mathbb C^\times.
\]
Evaluating the resulting polynomial identity at $Y=0$ shows that $B_0$
contains a nonzero $X^N$ term; with $\deg Q\le N$ this gives $\deg Q=N$.
Moreover, $X^s-\gamma Y$ divides $B_0$. The same substitution therefore
lowers $\deg Q$ by the argument for $P$.

Finally, if $m+N\le1+s$, then $s\le m$ and $N\ge1$ force $m=s$ and $N=1$.
Since $Y$ has weight $s\ge2$, no term of $Q$ involves $Y$, so
$Q=\alpha X+\beta$ with $\alpha\ne0$.
\end{proof}
\section{Tangent spaces}\label{sec:tangent}

We return to normalized maps in the standard coordinates $x,y$, so $[P,Q]=1$.
For a map with two directions, the factor multiplicities restrict the
degrees of the polynomial potentials associated with tangent vectors.

\begin{lemma}\label{lem:tangent}
Let $F=(P,Q)\in J_d^0$ have degree $d\ge2$.
Suppose a leading form of $F$ has two distinct linear factors, of
multiplicities $A$ and $B$. Put $h=d/\gcd(A,B)$.
Then $h\ge3$, and the solutions at $F$ of the equations obtained by linearizing
$[P,Q]=1$, $F(0)=0$ and $DF(0)=I_2$ form a space of dimension at most
$\lfloor 2d/h\rfloor$.
In particular,
\[
 \dim_F J_d^0\le\lfloor 2d/3\rfloor.
\]
\end{lemma}

\begin{proof}
Let $W$ be the component of $F$ that carries the specified leading form; it has
degree $d\ge2$, so \cref{lem:leading} applies and gives $A+B=d$. Hence
$\gcd(A,B)$ divides $d$, the number $h$ is an integer, and $h\ge3$.
It suffices to bound the solution space of the equations obtained by
linearizing $[P,Q]=1$ and the normalizations at $F$. That space contains the
Zariski tangent space of $J_d^0$ at $F$, even if the equations generate a
nonradical ideal, and the local dimension at a point never exceeds the
dimension of the Zariski tangent space there.

\smallskip
\noindent\emph{From a variation to a potential.}
Write the variation as $(P+\epsilon a,Q+\epsilon b)$ with $\epsilon^2=0$.
The polynomials $a,b$ lie in the ambient space of maps of degree at most $d$,
and linearizing $F(0)=0$ and $DF(0)=I_2$ removes their constant and linear
terms. The coefficient of $\epsilon$ in the determinant equation gives
\[
 da\wedge dQ+dP\wedge db=0.
\]
Thus the one-form $\omega=a\,dQ-b\,dP$ is closed.
By the polynomial Poincaré lemma there is a unique polynomial $H$ with
$dH=\omega$ and $H(0)=0$. Indeed, for each homogeneous part of $\omega$
with coefficients of degree $k$, contract with the Euler field and divide
by $k+1$. Since $2\le k\le 2d-1$, the degrees in $H$ range from $3$ to $2d$.
Taking exterior products with $dP$ and $dQ$ and using $[P,Q]=1$ gives
\[
 [P,H]=a,\qquad [Q,H]=b.
\]
Consequently $(a,b)\mapsto H$ identifies the solution space with a
linear space $V$ of potentials.

\smallskip
\noindent\emph{Counting the possible leading forms of a potential.}
For $0\ne H\in V$, put $r=\deg H$, so that $3\le r\le2d$. The bracket $[W,H]$ is
$a$ or $b$ and has degree at most $d$, while $r\ge3$ gives $d+r-2>d$, so the
top bracket $[W_d,H_r]$ vanishes. Contracting $dW_d\wedge dH_r=0$
with the Euler field shows that $H_r^d/W_d^r$ has zero differential
and is therefore constant.

Comparing multiplicities in $H_r^d=cW_d^r$, where $c\ne0$, shows that $H_r$ is a
product of the same two linear forms as $W_d$ and gives
$d\mid rA$ and $d\mid rB$, or equivalently $h\mid r$.
Moreover, the multiplicities $rA/d$ and $rB/d$ determine $H_r$
up to a scalar. Let $V_{\le r}$ consist of the potentials of degree at most $r$,
so that $V_{\le2}=0$ and $V=V_{\le2d}$.
Taking the degree-$r$ part embeds $V_{\le r}/V_{\le r-1}$ into the space of
homogeneous forms of degree $r$. Its image has dimension at most one
when $h\mid r$ and is zero otherwise.
Summing over $3\le r\le2d$ gives $\dim V\le\lfloor 2d/h\rfloor$.
\end{proof}
\section{Shears and dimension}\label{sec:shears}

\Cref{lem:tangent} handles maps with two directions at infinity.
For a map with one direction, we will count the parameters needed to
reconstruct it from a map of smaller degree. The key is to combine all
successive reductions in the same direction before counting parameters.

\subsection{Reduction in a fixed direction}\label{subsec:reduction}
Let $F\in J_d^0$ have degree $d\ge2$ and a leading form proportional
to $X^d$ for some linear form $X$. Choose a complementary coordinate $Y$.
Keeping $X,Y$ fixed, apply \cref{lem:reduction} as long as the current map
has degree greater than one and a leading form proportional to a power of $X$.
By \cref{lem:proportional} this condition does not depend on which leading form
is taken, and the component carrying it has the degree of the map.
Each step lowers the degree, so the process stops at a map $F'$ of degree $r<d$.

The substitutions of \cref{lem:reduction} are shears in the coordinates $X,Y$,
and these form an abelian group, so composing the inverses of the substitutions
adds a single polynomial $b(X)$ to $Y$. Each step contributes a power $X^{s_i}$
with $s_i\ge2$, and the degree has changed, so $b$ is a nonzero element of
$X^2\mathbb C[X]$. Thus
\begin{equation}\label{eq:shear-decomposition}
 F=F'\circ S,\qquad S\colon (X,Y)\longmapsto (X,Y+b(X)),
 \qquad b\in X^2\mathbb C[X],
\end{equation}
and we call such a map $S$ a \emph{shear}.
Put $s=\deg b\ge2$. Since $S$ fixes the origin and has identity derivative
there and determinant one everywhere, $F'\in J_r^0$.
If $r=1$, then $F'$ is the identity. Otherwise no leading form of $F'$
is proportional to $X^r$; we call this the \emph{stopping condition}.

\subsection{Counting the parameters of a shear}
For fixed $F'$ and $s$, we allow both $b$ and the direction of $X$ to vary.
The leading forms of $F'$ determine whether there are only finitely many possible directions.

\begin{lemma}\label{lem:shears}
Fix integers $r\ge1$ and $s\ge2$ and a map $F'\in J_r^0$ of degree $r$.
Consider the pairs $(X,b)$ consisting of a linear form $X$, taken up to a
nonzero scalar, and a polynomial $b\in X^2\mathbb C[X]$ of degree $s$, subject
to the condition that $r=1$ or that no leading form of $F'$ is proportional to
$X^r$. For each $X$ fix a complementary coordinate $Y$, write $S$ for the shear
of \eqref{eq:shear-decomposition} attached to $(X,b)$ and put $d=\deg(F'\circ S)$;
by the first paragraph of the proof neither the families below nor $d$ depends on
the choice of $Y$. The following bounds hold.
\begin{enumerate}
\item The pairs for which some leading form of $F'$ is not divisible by $X$
satisfy $d=sr$ and form a family of dimension at most $s$.
\item The pairs for which every leading form of $F'$ is divisible by $X$
satisfy $d\ge r+2(s-1)$ and form a family of dimension at most $s-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Only the direction of $X$ matters in choosing coordinates, and the choice of the
complementary coordinate does not matter either.
Indeed, if $X'=aX$ and $Y'=cY+\beta X$ with $ac\ne0$, then $S$ fixes $X'$
and sends $Y'$ to $Y'+cb(X'/a)$, again a polynomial of degree $s$ in
$(X')^2\mathbb C[X']$.
Every direction occurs in one of the two affine charts
\begin{equation}\label{eq:charts}
 (X,Y)=(x+ty,y)\qquad\text{and}\qquad (X,Y)=(tx+y,x),
 \qquad t\in\mathbb C,
\end{equation}
whose coordinate changes have determinant $1$ and $-1$.

In case (a), the chart parameter $t$ and the coefficients of $X^2,\dots,X^s$ in
$b$, the last of them nonzero, give the bound $s$.
A leading form not divisible by $X$ contains a $Y^r$ term, which after
substitution has degree $sr$. Every monomial $X^iY^j$ of either component
satisfies $i+j\le r$ and hence $i+sj\le r+(s-1)j\le sr$, with equality only for
$j=r$ and $i=0$. Thus no component has degree greater than $sr$, and nothing
cancels the term coming from $Y^r$, whence $d=sr$.

In case (b), $X$ must divide a fixed nonzero leading form of $F'$.
There are only finitely many possible directions, leaving at most $s-1$
parameters. The identity map has the leading forms $x$ and $y$, which are not
both divisible by $X$, so it cannot occur in this case and $r\ge2$.
By the stopping condition, the chosen leading form has a linear factor not proportional
to $X$. Taking that factor as the complementary coordinate $Y'$,
we obtain from \cref{lem:leading} a leading form $cX^A(Y')^B$ with
$A+B=r$ and $B\ge2$.

In these coordinates the shear still adds a polynomial of degree $s$ to $Y'$.
By \cref{lem:leading}, every monomial $X^i(Y')^j$ of the chosen component
satisfies $i\le A$ and $j\le B$. Thus only the corner $(A,B)$ attains
the maximum of $i+sj$. The degree of that component after substitution gives
\[
 d\ge A+sB=r+(s-1)B\ge r+2(s-1).
\]
\end{proof}

\subsection{Induction on the degree}
\begin{proof}[Proof of \cref{thm:dimension}]
We prove the two upper bounds simultaneously:
\begin{equation}\label{eq:normalized-bounds}
 \dim J_d^0\le d,\qquad
 \dim(J_d^0\setminus G_d^0)\le\lfloor 2d/3\rfloor.
\end{equation}
For $d=1$ the normalized space consists of the identity.
Assume $d\ge2$ and that both bounds hold for all smaller degree limits.
It remains to consider maps of degree exactly $d$.

At a map with two directions, \cref{lem:tangent} bounds the local dimension
by $\lfloor 2d/3\rfloor$. All these points therefore lie in the finite
union of irreducible components of dimension at most $\lfloor 2d/3\rfloor$.

\smallskip
\noindent\emph{Parameter spaces for one direction.}
Use \eqref{eq:shear-decomposition}. There are only finitely many choices
of $r,s$: we have $r<d$ by \cref{subsec:reduction} and $s\le d$ by
\cref{lem:shears}.
Fix $r,s$, a chart in \eqref{eq:charts} and one of the cases (a), (b).
Take the triples $(F',t,b)$ satisfying the corresponding conditions,
with $F'\in J_r^0$ of degree $r$, $\deg b=s$ and $\deg(F'\circ S)=d$.
Here $t$ determines $X,Y$ and $b\in X^2\mathbb C[X]$.
These conditions are constructible: degrees, divisibility by $X$ and the
stopping condition are all tested on coefficients in the chosen chart.

Consider the projection and the composition map
\[
 \pi\colon(F',t,b)\longmapsto F',\qquad
 \Phi\colon(F',t,b)\longmapsto F'\circ S.
\]
The coordinate changes in \eqref{eq:charts} have constant nonzero determinant,
so $\Phi$ is regular. Its image has dimension at most that of the parameter set.
By the fiber dimension theorem, the latter is at most $\dim\operatorname{im}\pi$
plus the maximum fiber dimension of $\pi$.
By \cref{lem:shears}, this last contribution is at most $s$ in case (a)
and $s-1$ in case (b).

\smallskip
\noindent\emph{All maps.}
If $r=1$, then $F'$ is the identity, case (a) applies and gives $s=d$, and
$\operatorname{im}\pi$ is the single point $\mathrm{id}$.
The dimension is therefore at most $d$. For $r\ge2$ the induction hypothesis
gives $\dim\operatorname{im}\pi\le r$.
Adding the fiber bound gives $r+s\le rs=d$ in case (a) and
$r+s-1\le d$ in case (b).

\smallskip
\noindent\emph{Noninvertible maps.}
Since $S$ is an automorphism, we need only restrict the projection to
$F'\in J_r^0\setminus G_r^0$, which is open in $J_r^0$ because $G_r^0$ is closed
there (\cref{subsec:affine}).
In particular $r\ge5$. Indeed, repeated degree reduction, changing direction
when necessary, preserves noninvertibility and lowers the degree at each step.
It cannot reach degree one, since a normalized map of degree one is the identity.
It must therefore end at a leading form with two distinct factors, whose
multiplicities are distinct and at least two by \cref{lem:leading}, so that map
has degree at least five and $r\ge5$.

The induction hypothesis now gives $\dim\operatorname{im}\pi\le\lfloor 2r/3\rfloor$. To obtain the second bound
in \eqref{eq:normalized-bounds}, it suffices to bound the fiber dimension
by $2(d-r)/3$, because dimensions are integers and
$\lfloor 2r/3\rfloor+2(d-r)/3\le 2d/3$.
In cases (a) and (b), respectively, we have
\[
 \begin{aligned}
 \frac{2(d-r)}3 &=\frac{2r(s-1)}3\ge 2(s-1)\ge s,\\
 \frac{2(d-r)}3 &\ge\frac{4(s-1)}3\ge s-1.
 \end{aligned}
\]
The first chain uses $r\ge3$, which follows from $r\ge5$, and both use $s\ge2$.
This completes the induction.

\smallskip
\noindent\emph{Equality and maximal components.}
Take $F'=\mathrm{id}$ and $s=d$ on the first chart of \eqref{eq:charts}.
The resulting shears form a family in $G_d^0$ with one parameter $t$
and $d-1$ coefficients of $b$. A leading form recovers the direction of
$x+ty$ and hence $t$. In these fixed coordinates the shear determines $b$.
The parameterization thus has singleton fibers over its image, so the image
has dimension $d$. By \eqref{eq:normalized-bounds},
$\dim G_d^0=\dim J_d^0=d$.

Finally, \eqref{eq:normalization} gives the asserted dimensions and upper
bound in $J_d$. If an irreducible component of dimension $d+5$ met
$J_d\setminus G_d$, the intersection would be open and dense in that component,
because $G_d$ is closed in $J_d$ \cite[I, Corollary (1.6)]{BCW}.
This contradicts $\lfloor 2d/3\rfloor+5<d+5$.
\end{proof}

\begin{remark}\label{rem:peretz}
For $d$ a prime or a product of two primes, Peretz states that $J_d(0)$ and its
subset of automorphisms have the same dimension, and deduces the reducibility of
$J_d(0)$ for $d\ge4$ \cite[Theorem~4.1]{Peretz}. \Cref{thm:dimension} gives the
equality for every $d\ge2$, and \cref{cor:reducible} the reducibility for every
$d\ge4$. In the argument of \cite[Theorem~4.1]{Peretz} the maps of
degree exactly $d$ are invertible by the classical result quoted there, and they
form an open subset of $J_d(0)$. An open subset of a reducible variety can miss
a component of largest dimension, so the maps of lower degree still have to be
bounded; the induction above does that.
\end{remark}

\end{document}